\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp Two-Term Capacity Asymptotics for Egyptian Fractions via Rational Grid Representations},pdfauthor={Pengcheng Chen},pdfsubject={Capacity bounds and modular covering for reciprocal subset sums}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}\newcommand{\E}{\mathbb E}
\newcommand{\lcmop}{\operatorname{lcm}}
\newcommand{\norm}[1]{\left\|#1\right\|}

\title[Two-term capacity asymptotics]{Sharp Two-Term Capacity Asymptotics for Egyptian Fractions via Rational Grid Representations}
\author{Pengcheng Chen}
\date{Version 0.4.1 --- November 27, 2026}
\begin{document}
\begin{abstract}
Let $T_*(m)$ be the least $N$ for which the integer $m$ is a sum of distinct reciprocals of positive integers at most $N$. We prove the two-term expansion
\[
\log T_*(m)=m-\gamma+\frac{(\log m)^2}{2m}
+\frac{\log m\log\log m}{m}
+O\!\left(\frac{\log m\log\log\log m}{m}\right).
\]
The leading correction has the constant conjectured by Croot. The construction uses a fixed rational-grid reservoir and an adaptive scaling argument. For a prime $p$, if $f(p)$ is the least length of an initial interval whose reciprocal subset sums cover $\mathbb F_p$, we also obtain $f(p)=\log p(\log\log p)^{1+o(1)}$. The two capacity terms result from an upper bound for the local deletion cost and an exceptional-prime count based on the number of distinct rational subset sums. All auxiliary covering and exact-completion steps are included.
\end{abstract}
\maketitle

\section{Introduction and main theorems}
For a finite set $A\subset\mathbb N$, put $w(A)=\sum_{n\in A}1/n$. Write $[X]=\{1,\ldots,\lfloor X\rfloor\}$, $H_N=w([N])$, and
\[
T_*(m)=\min\{N\in\mathbb N:\exists A\subseteq[N],\ w(A)=m\}.
\]
A minimum of an empty set is interpreted as $+\infty$. All logarithms are natural. For large $N$ define
\begin{equation}\label{eq:scales}
 \ell=\log N,\quad L=\log\ell,\quad
 \Delta_N=L^2/\ell,\quad
 a_N=\frac{L^2}{2\ell}+\frac{L\log L}{\ell},\quad
 b_N=\frac{L\log\log L}{\ell}.
\end{equation}
All asymptotic statements involving iterated logarithms concern sufficiently large arguments.

Croot \cite{croot} proved capacity-loss bounds with constants $1/2$ and $9/2$ on the scale $\Delta_N$, and conjectured that the constant $1/2$ is sharp. Yokota \cite{yokota} improved the lower estimate for the number of representable integers, obtaining the constant $\pi^2/3$. The two terms in the capacity loss and the corresponding expansion of $\log T_*(m)$ already appear in the author's work on simultaneous packings \cite{chenpack}. Here we give an independent scalar proof using rational grids and their projections modulo primes. We also obtain quantitative bounds for the modular covering length $f(p)$ and the rational-grid height $G(y)$, defined below.

\begin{theorem}[Two-term capacity bound]\label{thm:sharp}
There is an absolute constant $C>0$ such that for all sufficiently large $N$ and all positive integers $m$:
\begin{enumerate}
\item If $H_N-m\ge a_N+C b_N$, then $m=w(A)$ for some $A\subseteq[N]$.
\item If $H_N-m<a_N-C b_N$, then there is no such set.
\end{enumerate}
\end{theorem}
\begin{corollary}[Inverse threshold]\label{cor:threshold}
As $m\to\infty$,
\begin{equation}\label{eq:sharpT}
\begin{split}
 \log T_*(m)=m-\gamma+\frac{(\log m)^2}{2m}
 +\frac{\log m\log\log m}{m}
 +O\!\left(\frac{\log m\log\log\log m}{m}\right).
\end{split}
\end{equation}
In particular, the first two corrections are unchanged upon writing $T_*(m)e^{\gamma-m}-1$ in place of $\log T_*(m)-(m-\gamma)$.
\end{corollary}

For a prime $p$, let $f(p)$ be the least integer $z<p$ such that all residues in $\mathbb F_p$ are reciprocal subset sums of $[z]$. Existence follows, for example, by using singletons in $[p-1]$ and the empty set. Eppstein \cite{eppstein} suggested that $f(p)$ might have order $\log p$. The distinction between the number of subsets and the number of distinct rational sums is essential here; the latter was studied by Bleicher and Erd\H{o}s \cite{be}.
\begin{theorem}[Short modular coverage]\label{thm:mod}
For sufficiently large primes $p$, every residue in $\mathbb F_p$ has a representation by distinct reciprocals of denominators at most
\begin{equation}\label{eq:modbound}
 C\log p\,\log\log p\,(\log\log\log p)^{12},
\end{equation}
with real reciprocal sum in $[1/4,1/2]$. Furthermore,
\begin{equation}\label{eq:modlower}
 f(p)\gg \frac{\log p\,\log\log p}{\log\log\log p}.
\end{equation}
Consequently $f(p)=\log p(\log\log p)^{1+o(1)}$.
\end{theorem}

Let $K_y=\operatorname{lcm}(1,\ldots,\lfloor y\rfloor)$. Define $G(y)$ to be the smallest $B$ such that every point in $K_y^{-1}\mathbb Z\cap[1/4,1/2]$ is a sum of distinct reciprocals with denominators at most $B$. Our grid estimates give a corresponding result.
\begin{theorem}[Rational-grid size]\label{thm:G}
As $y\to\infty$,
\[
 \left(\frac1{\log 2}-o(1)\right)y\log y
 \le G(y)\ll y\log y(\log\log y)^{12}.
\]
In particular $G(y)=y(\log y)^{1+o(1)}$.
\end{theorem}

We distinguish two constructions: a fixed bounded-weight reservoir, used in the exact-completion step, and an adaptively scaled representation, used to improve the maximum denominator. The proof of Theorem~\ref{thm:sharp} is entirely scalar. The companion manuscript \cite{companion} proves equality of the scalar and disjoint-partition thresholds, and a sharper entropy estimate; none of its results is needed here.
\section{An auxiliary modular subset-sum lemma}\label{sec:cover}
For a positive integer $n$, write $P^*(n)$ for its largest prime-power divisor, with $P^*(1)=1$. Thus $P^*(n)\le y$ if and only if $n\mid K_y$, where
\[
 K_y=\lcmop(1,\ldots,\lfloor y\rfloor).
\]
We use the classical quantitative prime number theorem (PNT), $\pi(x)=\operatorname{Li}(x)+O(xe^{-c\sqrt{\log x}})$ for an absolute $c>0$ (see \cite[Chapter 6]{mv}). It gives $\log K_y=\psi(y)=(1+o(1))y$ and $\pi(2y)-\pi(y)\asymp y/\log y$. For a prime $s$, reduction of a rational modulo $s$ is understood only when its reduced denominator is coprime to $s$.

\begin{lemma}[Auxiliary primes]\label{lem:fourier}
Let $x$ be sufficiently large, and put
\[
 M=\lceil(\log x)^{12}\rceil,\qquad k=\lceil(\log x)^{10}\rceil.
\]
For every prime $s\le x$, every set $B$ of $k$ distinct primes in $[M,2M]$ with $s\notin B$, and every $h\in\F_s$, there is a subset $E\subseteq B$ such that $\sum_{b\in E} b^{-1}=h$ in $\F_s$.
\end{lemma}
\begin{proof}
Set $\eta=(\log x)^{-4}$ and fix $h\in\{1,\ldots,s-1\}$. If $\norm{hb^{-1}/s}\le\eta$, where the norm is distance to the nearest integer and any integer representative of $hb^{-1}$ is used, there is an integer $v$ with $|v|\le\eta s$ and
\[
 bv=h+js,\qquad |j|\le 2M\eta+1.
\]
Every integer $h+js$ is nonzero and has absolute value at most $(2M\eta+2)x$. It has at most $O(\log x/\log M)$ distinct prime divisors in $[M,2M]$; here $M$ is a fixed power of $\log x$ up to rounding. Hence the number of exceptional $b$ is at most
\[
 O\left((1+M\eta)\frac{\log x}{\log M}\right)
 =O\left(\frac{(\log x)^9}{\log\log x}\right)=o(k),
\]
uniformly in $h,s,B$.

Let $Z=\sum_{b\in B}\xi_b b^{-1}$ in $\F_s$, with independent Bernoulli$(1/2)$ variables $\xi_b$. The elementary bound $|\cos(\pi u)|\le \exp(-c\norm{u}^2)$ for an absolute $c>0$ gives
\[
 |\E e^{2\pi ihZ/s}|=
 \prod_{b\in B}|\cos(\pi hb^{-1}/s)|
 \le e^{-c k\eta^2/2}.
\]
For large $x$ this holds at every nonzero frequency, since at least $k/2$ factors are nonexceptional. Fourier inversion now yields, for each $a\in\F_s$,
\[
 \PP(Z=a)\ge \frac{1-(s-1)e^{-c k\eta^2/2}}s>0,
\]
because $s\le x$ and $k\eta^2\ge (\log x)^2$. A positive probability gives a subset with the required sum.
\end{proof}

This elementary argument is a deliberately nonoptimal version of the auxiliary-prime method in \cite[Proposition 2]{croot}. Its important feature here is uniformity in the smaller prime modulus $s$.

\section{Rational grid representations}\label{sec:grid}
\begin{lemma}[Mixed-radix expansion]\label{lem:radix}
For every integer $J\ge2$ and every $0\le r<1$ with $K_Jr\in\Z$, there are digits $u_q$ indexed by prime powers $q=s^a\le J$, with $0\le u_q\le s-1$, such that
\begin{equation}\label{eq:radix}
 r=\sum_{q=s^a\le J}\frac{u_q}{K_q}.
\end{equation}
For each nonzero digit, $K_q/u_q$ is an integer with $P^*(K_q/u_q)=q$. In particular the nonzero terms in \eqref{eq:radix} are distinct unit fractions with denominators dividing $K_J$.
\end{lemma}
\begin{proof}
At each prime power $q=s^a$, $K_q=sK_{q-1}$, and between prime powers the least common multiple is constant. Starting with the largest prime power, choose the digit to be the residue of the current numerator modulo $s$ when the current rational is written with denominator $K_q$. Subtracting $u_q/K_q$ leaves a rational with denominator dividing $K_{q-1}$. Repetition leaves an integer after the last step. The digit sum is between $0$ and
\[
 \sum_{q=s^a\le J}\frac{s-1}{K_q}
 =\sum_{q=s^a\le J}\left(\frac1{K_{q-1}}-\frac1{K_q}\right)
 =1-\frac1{K_J}.
\]
Since the input was in $[0,1)$, the remaining integer is zero. If $u_q\ne0$, then $u_q<s\le q$ gives $u_q\mid K_q$ and $s\nmid u_q$. Thus the prime power $q$ remains a divisor of $K_q/u_q$ and no larger prime power can divide it. This also proves distinctness across different $q$.
\end{proof}

\begin{theorem}[A fixed rational-grid reservoir]\label{thm:grid}
For all sufficiently large real $y$, there exists a set $G_y$ of positive integers such that
\begin{equation}\label{eq:gridprops}
 n\mid K_y\ (n\in G_y),\qquad \max G_y\ll y(\log y)^{12},\qquad w(G_y)\ll1.
\end{equation}
Every rational number $r\in[1/4,1/2]$ with $K_yr\in\Z$ is $w(E)$ for some $E\subseteq G_y$. The implied constants are absolute, and $G_y$ is independent of $r$.
\end{theorem}
\begin{proof}
Let $J=\lfloor(\log y)/2\rfloor$. For each prime power $q=s^a$ in $(J,y]$, put
\[
 M_q=\lceil(\log q)^{12}\rceil,\qquad k_q=\lceil(\log q)^{10}\rceil.
\]
Choose $k_q$ distinct primes $B_q\subseteq[M_q,2M_q]\setminus\{s\}$, using the PNT. For all sufficiently large $y$, $2M_q<q$ uniformly for $q>J$: indeed $(\log q)^{12}/q\to0$ as $q\to\infty$ and $J\to\infty$. Define
\[
 P_q=\{qb:b\in B_q\},\qquad P=\bigcup_{J<q\le y}P_q,
\]
where all unions indexed by $q$ are over prime powers. Each element of $P_q$ has largest prime-power divisor $q$, since $b<q$ is prime and $b\ne s$. It divides $K_y$, and it is at most $2q M_q\ll y(\log y)^{12}$. The pools $P_q$ are pairwise disjoint. By Lemma~\ref{lem:fourier} with $x=q$,
\begin{equation}\label{eq:gridcover}
 \{q\,w(E)\bmod s:E\subseteq P_q\}=\F_s.
\end{equation}
Moreover,
\begin{equation}\label{eq:gridmass}
 w(P)\le\sum_{J<q\le y}\frac{k_q}{qM_q}
 \ll\sum_{n>J}\frac1{n(\log n)^2}\ll\frac1{\log J}=o(1).
\end{equation}

Given $r$ as in the theorem, process the prime powers in $(J,y]$ in decreasing order. At the step $q=s^a$, let $\rho$ be the current residual. Its denominator divides $K_q$ by induction (for the first step, it divides $K_y=K_q$). In particular, the reduced denominator of $q\rho$ is coprime to $s$. Choose $E_q\subseteq P_q$ so that $q\,w(E_q)\equiv q\rho\pmod s$, by \eqref{eq:gridcover}. Then the reduced denominator of $\rho-w(E_q)$ divides $K_{q-1}$: it divides $K_q$, and its $s$-adic exponent is at most $a-1$. No larger prime-power factor is introduced. This proves the induction, since $K_j$ is constant between consecutive prime powers. After all steps the residual $\rho'$ satisfies
\[
 K_J\rho'\in\Z,\qquad 1/4-o(1)\le\rho'\le1/2,
\]
by \eqref{eq:gridmass}. In particular, $0<\rho'<1$ for large $y$.

Apply Lemma~\ref{lem:radix} to $\rho'$. All its possible denominators belong to the fixed set
\[
 R_J=\{K_q/u:q=s^a\le J,\ 1\le u<s\}.
\]
This set is disjoint from $P$ by the largest prime-power divisor, and $\max R_J\le K_J=y^{1/2+o(1)}$. Also
\[
 w(R_J)=\sum_{q=s^a\le J}\frac{s(s-1)}{2K_q}\ll1,
\]
since $K_q\ge e^{q/2}$ for all sufficiently large $q$ by the PNT. Defining $G_y=P\cup R_J$ proves \eqref{eq:gridprops}. The selected $E_q$, together with the mixed-radix denominators, form a subset of $G_y$ of weight exactly $r$. No denominator is repeated.
\end{proof}

\section{Adaptive scaling and modular covering}\label{sec:adaptive}
\begin{lemma}[Projection of a grid]\label{lem:projection}
If $y<p$ and $K_y>4p$, then for each $h\in\mathbb F_p$ there is a rational $r\in[1/4,1/2]$ with $K_yr\in\mathbb Z$ and $r\equiv h\pmod p$. Thus any representation theorem for this grid using denominators dividing $K_y$ gives a corresponding modular covering theorem.
\end{lemma}
\begin{proof}
The integer interval $[K_y/4,K_y/2]$ has length greater than $p$. Choose an integer $v$ in it congruent to $hK_y$ modulo $p$. Then $r=v/K_y$ has the claimed properties because $p\nmid K_y$.
\end{proof}

Applying Lemma~\ref{lem:projection} with $y=\lceil2\log p\rceil$ to Theorem~\ref{thm:grid} gives, uniformly for large primes $p$, a covering of every residue with real weight in $[1/4,1/2]$ using denominators at most $C\log p(\log\log p)^{12}$, all coprime to $p$. Indeed $\log K_y=(1+o(1))y$ gives $K_y=p^{2+o(1)}$.

\begin{lemma}[Adaptive grid bound]\label{lem:adaptive}
Let $F:[2,\infty)\to[1,\infty)$ be nondecreasing with $F(x)=(\log x)^{O(1)}$. Suppose that for every prime $s$, every residue in $\mathbb F_s$ is $w(B)\pmod s$ for some set of distinct positive integers $B\subseteq[F(s)]$ coprime to $s$, with $w(B)\le1$. Then, for all sufficiently large $y$, every $r\in K_y^{-1}\mathbb Z\cap[1/4,1/2]$ is a sum of distinct reciprocals of divisors of $K_y$ at most $O(yF(y))$.
\end{lemma}
\begin{proof}
Set $J=\lfloor(\log y)/2\rfloor$. For every prime power $q=s^a\in(J,y]$, choose an integer $t_q$ coprime to $s$ with
\[
 \min\{\sqrt q,y/q\}\le t_q\le\min\{\sqrt q,y/q\}+2.
\]
Such an integer exists since at most one of any two consecutive integers is divisible by $s$. At the stage $q$ of descending elimination, let $h$ be the residue of $q$ times the current residual modulo $s$. The assumption supplies $B_q\subseteq[F(s)]$ with $w(B_q)\le1$ and $w(B_q)\equiv t_qh\pmod s$, each $b\in B_q$ coprime to $s$. Subtract the sum of the reciprocals with denominators $qt_q b$ for $b\in B_q$. Multiplying that sum by $q$ gives $w(B_q)/t_q\equiv h\pmod s$.

Uniformly for $q>J$, one has
\[
 t_q F(s)\le(\sqrt q+2)F(q)<q
\]
for large $y$. Thus every chosen denominator has largest prime-power divisor precisely $q$, divides $K_y$, and is at most $3yF(y)$ because $qt_q\le y+2q\le3y$. The same descending induction as in Theorem~\ref{thm:grid} is therefore valid; disjointness follows from the largest prime-power divisor. The total actually subtracted weight, independently of the required residues, is bounded by
\begin{align*}
 \sum_{J<q\le y}\frac{1}{qt_q}
 &\le \sum_{n>J} n^{-3/2}+\frac{1}{y}\#\{q\le y:q\text{ a prime power}\}\\
 &=O(J^{-1/2})+O(1/\log y)=o(1).
\end{align*}
The prime-power count follows from the PNT and $O(\sqrt y\log y)$ higher powers. The residual is positive, below $1$, and has denominator dividing $K_J$. Lemma~\ref{lem:radix} completes it with denominators at most $K_J=y^{1/2+o(1)}$. All final denominators are distinct. This argument bounds the selected weights, not the weight of a fixed reservoir containing every possible adaptive selection.
\end{proof}

For the finitely many small primes not covered by the first projection, choose $s-1$ distinct integers congruent to $1\pmod s$ and large enough that their total reciprocal weight is at most $1$. Subsets of these supply all residues. Enlarging a constant therefore yields a nondecreasing $F(x)\ll\log(2x)(\log\log(4x))^{12}$ satisfying Lemma~\ref{lem:adaptive}. It follows that
\begin{equation}\label{eq:Gupper}
 G(y)\ll y\log y(\log\log y)^{12}.
\end{equation}
A second projection with $y=\lceil2\log p\rceil$ proves \eqref{eq:modbound}, including the real weight constraint.

\section{The distinct-sum obstruction}\label{sec:distinct}
Define $\mathcal S(z)=\{w(E):E\subseteq[z]\}$, a set of rational values, not a multiset of representations.
\begin{lemma}[Distinct reciprocal subset sums]\label{lem:distinct}
For large real $z$,
\begin{equation}\label{eq:distinct}
 \log|\mathcal S(z)|\ll\frac{z\log\log z}{\log z}.
\end{equation}
\end{lemma}
\begin{proof}
This elementary bound is of the type obtained by Bleicher and Erd\H{o}s \cite{be}. Set $Y_z=z/\log z$ and split $[z]$ into $V_z=\{n:P^*(n)\le Y_z\}$ and $D_z=[z]\setminus V_z$. The values of $w(E)$ with $E\subseteq V_z$ lie in $K_{Y_z}^{-1}\mathbb Z\cap[0,H_{\lfloor z\rfloor}]$, so their number is at most $1+K_{Y_z}H_{\lfloor z\rfloor}$. The PNT gives the logarithm of this bound as $O(z/\log z)$. For the other set, use
\[
 |D_z|\le\sum_{Y_z<q\le z}\left\lfloor\frac zq\right\rfloor
 \ll\frac{z\log\log z}{\log z}.
\]
Indeed partial summation over primes gives $\sum_{Y_z<p\le z}p^{-1}=O(\log\log z/\log z)$, and the higher prime powers contribute $O(\sqrt z(\log z)^2)$, which is negligible. Splitting each subset across the two sets proves $|\mathcal S(z)|\le (1+K_{Y_z}H_{\lfloor z\rfloor})2^{|D_z|}$ and hence \eqref{eq:distinct}.
\end{proof}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:mod}]
For $z=f(p)<p$, reduction modulo $p$ cannot yield more distinct residues than there are distinct rational subset sums. Thus $p\le|\mathcal S(z)|$. The number of subsets gives $z\ge\log p/\log2$, and the bound \eqref{eq:modbound} supplies the upper estimate. In particular $\log z\sim\log\log p$ and $\log\log z\sim\log\log\log p$. Applying \eqref{eq:distinct} gives \eqref{eq:modlower}. Together the bounds prove the asserted logarithmic scale. In particular the proposed order $\Theta(\log p)$ fails already by the distinct-sum obstruction.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:G}]
The upper bound is \eqref{eq:Gupper}. Take a prime $q\le y$ with $q\sim y$, which exists by the PNT, and write $B=G(y)$. If $B\ge q^2$ there is nothing to prove. Otherwise $v_q(K_y)=1$, and every denominator at most $B$ has $q$-adic exponent at most one. The residues of $qr$ as $r=v/K_y$ ranges over the grid fill $\mathbb F_q$, since $K_y/4>q$. In any representation of $r$, only denominators divisible by $q$ contribute to $qr$ modulo $q$. There are at most $\lfloor B/q\rfloor$ such denominators, so $q\le2^{\lfloor B/q\rfloor}$, giving $B\ge q\log q/\log2$. This proves the stated lower bound. One may also use Theorem~\ref{thm:mod} directly here: these multiples force $\lfloor B/q\rfloor\ge f(q)$ if $B<q^2$.
\end{proof}

\section{Large prime blocks and the local loss}\label{sec:loss}
Fix the following parameters throughout the capacity argument:
\begin{equation}\label{eq:Y}
 M_N=\lceil\ell^{1000}\rceil,\qquad Y=N/(4M_N),\qquad V=\{n\in[N]:P^*(n)\le Y\}.
\end{equation}
For all large $N$, $Y>\sqrt N$ and $4M_N<Y$. For primes $p>Y$ put
\begin{equation}\label{eq:lambda}
 z_p=\lfloor N/p\rfloor,\quad
 \lambda_p(z_p)=\min_{\substack{E\subseteq[z_p]\\ w(E)\equiv H_{z_p}\pmod p}}w(E),\quad
 \Lambda(N)=\sum_{Y<p\le N}\frac{\lambda_p(z_p)}p.
\end{equation}
The minima exist since the whole interval is an admissible deletion. Distinct blocks $p[z_p]$ are disjoint and $z_p<p$.

\begin{lemma}[Weighted prime sums]\label{lem:prime}
Uniformly for $2\le Z$ with $\log Z=O(L)$,
\begin{align}
 \sum_{N/Z<p\le N}\frac1p&\ll\frac{1+\log Z}{\ell},\label{eq:prime1}\\
 \sum_{N/Z<p\le N}\frac{H_{\lfloor N/p\rfloor}}p
 &=\frac{(\log Z)^2}{2\ell}+O\!\left(\frac{1+\log Z}{\ell}\right).\label{eq:prime2}
\end{align}
The constants may depend on the fixed bound in $\log Z=O(L)$.
\end{lemma}
\begin{proof}
Partial summation with the quantitative PNT in Section~\ref{sec:cover} gives \eqref{eq:prime1}. More explicitly the integral is $\int_{N/Z}^N (t\log t)^{-1}\,dt$ and the error from the prime-counting remainder is $O((1+\log Z)e^{-c'\sqrt\ell})$ for some $c'>0$. For \eqref{eq:prime2}, replace $H_{\lfloor N/p\rfloor}$ by $\log(N/p)+O(1)$ at the cost in \eqref{eq:prime1}. The remaining weighted sum has main integral
\[
 \int_{N/Z}^{N}\frac{\log(N/t)}{t\log t}\,dt
 =\int_0^{\log Z}\frac{u}{\ell-u}\,du
 =\frac{(\log Z)^2}{2\ell}+O\!\left(\frac{(\log Z)^3}{\ell^2}\right).
\]
The prime-counting remainder contributes $O((1+\log Z)^2 e^{-c'\sqrt\ell})$ by the boundary term and the integral of the absolute derivative. Both errors are absorbed in the displayed bound.
\end{proof}

\begin{proposition}[Two-term local loss]\label{prop:loss}
With the definitions in \eqref{eq:Y}--\eqref{eq:lambda},
\begin{equation}\label{eq:loss}
 \Lambda(N)=\frac{L^2}{2\ell}+\frac{L\log L}{\ell}+O\!\left(\frac{L\log\log L}{\ell}\right)=a_N+O(b_N).
\end{equation}
For every fixed $\varepsilon>0$, one also has
\begin{equation}\label{eq:C}
 \sum_{Y<p\le N/\ell^{1+\varepsilon}}\frac{\lambda_p(z_p)}p=O(L/\ell)=o(\Delta_N).
\end{equation}
If $w(A)$ is an integer for $A\subseteq[N]$, then $H_N-w(A)\ge\Lambda(N)$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:mod}, the residues $H_{z_p}$ have representations of weight at most $1/2$ within $[z_p]$ whenever $z_p\ge Z_+-1$, where
\[
 Z_+=C_+\ell L(\log L)^{12}
\]
with a sufficiently large constant $C_+$. The floor is harmless with this choice. Hence $\lambda_p(z_p)\le1/2$ for $Y<p\le N/Z_+$. This proves \eqref{eq:C} by \eqref{eq:prime1}, since $Z_+=o(\ell^{1+\varepsilon})$. Elsewhere use $\lambda_p(z_p)\le H_{z_p}$. The resulting upper bound is
\[
 \Lambda(N)\le\frac{(\log Z_+)^2}{2\ell}+O(L/\ell).
\]
Here and below $\log Z_+=L+\log L+12\log\log L+O(1)$. Its square gives the upper half of \eqref{eq:loss}.

For the lower half put $Z_-=\ell L/(\log L)^2$ and $K=K_{Z_-}$. By Lemma~\ref{lem:distinct},
\[
 \log|\mathcal S(Z_-)|\ll\frac{Z_-\log\log Z_-}{\log Z_-}
 \ll\frac{\ell}{\log L}=o(\ell).
\]
For each nonzero $r\in\mathcal S(Z_-)$, the integer $Kr$ is positive, with $\log(Kr)\le \log(K H_{\lfloor Z_-\rfloor})=O(Z_-)$. Thus it has at most $O(Z_-/\ell)$ distinct prime divisors above $N/Z_-$ (since those primes have logarithm $(1-o(1))\ell$). The number of primes above $N/Z_-$ dividing any such integer is at most $N^{o(1)}$. Outside this exceptional set, every nonempty subset of $[z_p]\subseteq[Z_-]$ has nonzero weight modulo $p$: otherwise $p\mid Kr$, since $p>Z_-$ for large $N$. Consequently $\lambda_p(z_p)=H_{z_p}$ for these primes. Their exceptional counterparts have total possible contribution at most $N^{o(1)}Z_- H_{\lfloor Z_-\rfloor}/N=N^{-1+o(1)}$. We obtain
\[
 \Lambda(N)\ge\frac{(\log Z_-)^2}{2\ell}-O(L/\ell)-N^{-1+o(1)}.
\]
Since $\log Z_-=L+\log L-2\log\log L$, this proves \eqref{eq:loss} by expanding both squares; terms of size $(\log L)^2/\ell$ are $O(b_N)$.

For the last claim multiply $w(A)$ by $p$ and reduce modulo $p$. As $p^2>N$, this yields $w(\{j\le z_p:pj\in A\})\equiv0\pmod p$. The complementary set has weight at least $\lambda_p(z_p)$. The prime blocks are disjoint, so summing their deletion costs gives the necessary inequality.
\end{proof}
\section{From local loss to the sharp integral threshold}\label{sec:capacity}
For each prime $p>Y$, choose $E_p\subseteq[z_p]$ attaining the minimum in \eqref{eq:lambda}, and let
\[
 F_p=\{pj:j\in[z_p]\setminus E_p\},\qquad F=\bigcup_{Y<p\le N}F_p.
\]
Then $w(F_p)=p^{-1}w([z_p]\setminus E_p)$ has reduced denominator dividing $K_Y$: the factor $p$ cancels by the defining congruence, and all other denominator prime powers are at most $z_p<Y$. Thus $K_Yw(F)\in\Z$. We also have
\begin{equation}\label{eq:Fsmall}
 w(F)\le\sum_{Y<p\le N}\frac{H_{z_p}}p=O(\Delta_N)=o(1)
\end{equation}
by Lemma~\ref{lem:prime}.

Define the set of omitted large higher prime-power multiples by
\[
 D_2=\{n\le N:\exists s^a\mid n,\ s\text{ prime},\ a\ge2,\ s^a>Y\}.
\]
The number of prime powers $s^a\le N$ with $a\ge2$ is $O(\sqrt N\log N)$. Consequently
\begin{equation}\label{eq:D2}
 w(D_2)\le\sum_{\substack{Y<s^a\le N\\a\ge2}}\frac{H_{\lfloor N/s^a\rfloor}}{s^a}
 \ll\frac{\sqrt N\ell^2}{Y}=o(\Delta_N).
\end{equation}
Here $w(D_2)$ denotes the actual set weight, not the possibly repeated sum on the right. The set $D_2$ is disjoint from all the prime blocks above $Y$: for different primes their large powers would have product greater than $N$, and a prime $p>Y$ cannot have $p^2\le N$. These observations give the exact identity
\begin{equation}\label{eq:mass}
 w(V)+w(F)=H_N-\Lambda(N)-w(D_2).
\end{equation}

\begin{lemma}[Scaled grid completion]\label{lem:completion}
There is a fixed set $Q\subseteq[N]$, disjoint from $F$, with $w(Q)=O(\ell^{-3})$, that represents every rational $r$ satisfying $K_Yr\in\Z$ and $1/(4t)\le r\le1/(2t)$, where $t=\lceil\ell^3\rceil$.
\end{lemma}
\begin{proof}
Apply Theorem~\ref{thm:grid} at $y=Y$ and take $Q=tG_Y=\{tn:n\in G_Y\}$. It is a set of distinct integers of weight $w(G_Y)/t=O(\ell^{-3})$. Its largest element is $O(tY(\log Y)^{12})<N$ for large $N$ by \eqref{eq:Y}. Every prime factor of any $tn$ is at most $Y$, since $n\mid K_Y$ and $t<Y$. Thus $Q\cap F=\varnothing$. Some elements of $Q$ may have a prime-power divisor above $Y$; we do not require $Q\subseteq V$. For a target $r$ in the stated interval, $tr\in[1/4,1/2]$ and $K_Ytr\in\Z$. The grid theorem represents $tr$ inside $G_Y$. Scaling the selected denominators by $t$ gives $r$ inside $Q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
The necessary condition follows from Proposition~\ref{prop:loss} by taking $C$ larger than the absolute error constant in \eqref{eq:loss}. For sufficiency take $C$ larger still and suppose $H_N-m\ge a_N+C b_N$. Since $w(D_2)=O(N^{-1/2}\ell^{1002})$ and $w(Q)=O(\ell^{-3})$, both $o(b_N)$, \eqref{eq:mass} and Lemma~\ref{lem:completion} give
\[
 w(V\setminus Q)+w(F)\ge m
\]
for all sufficiently large $N$, uniformly in $m$. Set $d=3/(8t)$ and $b=m-d-w(F)>0$, using \eqref{eq:Fsmall} and $m\ge1$. We seek $B\subseteq V\setminus Q$ with $w(B)=b+O(N^{-1/4})$.

For clarity, here is a uniform construction even for small $m$. Let $L_0=(V\setminus Q)\cap[N^{1/4}]$ and $L_1=(V\setminus Q)\setminus L_0$. We have $w(L_0)\le\ell/4+O(1)$ and $w(L_1)=3\ell/4+O(1)$, since the total loss $w([N]\setminus V)+w(Q)$ is $O(\Delta_N)$ by Lemma~\ref{lem:prime} and \eqref{eq:D2}. If $b\ge w(L_0)$ start with $L_0$; otherwise start with the empty set. In either case the starting weight is at most $b$, and adding all of $L_1$ would reach at least $b$. Add elements of $L_1$ in any fixed order, stopping before the first addition that would exceed $b$ (or when equality holds). Each such reciprocal is at most $N^{-1/4}$. Thus we obtain a subset $B$ with $0\le b-w(B)\le N^{-1/4}$.

The residual
\[
 r=m-w(F)-w(B)=d+O(N^{-1/4})
\]
has denominator dividing $K_Y$ and lies in $[1/(4t),1/(2t)]$ for large $N$. Lemma~\ref{lem:completion} gives $E\subseteq Q$ with $w(E)=r$. The three sets $F,B,E$ are pairwise disjoint and lie in $[N]$, so their union has weight $m$. Notice that only $Q\cap V$ was withheld from $V$; it is immaterial whether the final selected $E$ contains an element of $Q\setminus V$. This proves the sufficient condition.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:threshold}]
Write
\[
 A_m=\frac{(\log m)^2}{2m}+\frac{\log m\log\log m}{m},\qquad
 B_m=\frac{\log m\log\log\log m}{m}.
\]
For a fixed sufficiently large $C_1$, take
\[
 N_\pm=\left\lfloor\exp(m-\gamma+A_m\pm C_1B_m)\right\rfloor.
\]
The harmonic estimate $H_N=\log N+\gamma+O(N^{-1})$ and the fact that $\log N_\pm=m+O(1)$ give $a_{N_\pm}=A_m+o(B_m)$, $b_{N_\pm}\sim B_m$ and $H_{N_\pm}-m=A_m\pm C_1 B_m+O(N_\pm^{-1})$. Thus Theorem~\ref{thm:sharp}, with $C_1$ larger than its constant, shows that $N_-<T_*(m)\le N_+$ by monotonicity. Taking logarithms proves \eqref{eq:sharpT}. The squared exponential correction $O((\log m)^4/m^2)$ is $o(B_m)$, which justifies the corresponding relative expansion of $T_*(m)$.
\end{proof}

\section{Scope and dependencies}
The principal loss from large prime blocks is evaluated in Proposition~\ref{prop:loss}. Its second term uses an exceptional-prime bound rather than asserting that every block of length $Z_-$ is forbidden. The first grid construction in Theorem~\ref{thm:grid} is fixed and has bounded total weight; the adaptive construction in Lemma~\ref{lem:adaptive} need not have this stronger reservoir property. The exact scalar completion uses only the fixed construction. This distinction avoids inferring a bound on the union of adaptive selections from a bound on a single selection.

The sharp constant $1/2$ follows in particular from Theorem~\ref{thm:sharp}; the additional term has coefficient $1$. The logarithmic scale of modular covering is matched but the remaining iterated-log factors in the upper and lower bounds are not resolved. All bounds are asymptotic and the constructions do not furnish practical numerical thresholds for moderate $N$.

\medskip\noindent\textit{Lean formalization.} The accompanying Lean~4 project formalizes the results of this paper in the module \texttt{Egyptian.PaperI}. For Lemma~\ref{lem:prime}, it proves both estimates uniformly over the stated range of $Z$, including $Z=2$.

\end{document}